\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=30mm,top=29mm,bottom=29mm,headheight=15pt,headsep=14pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,bm,booktabs,enumitem}
\usepackage{microtype,xcolor,tikz,fancyhdr}
\usetikzlibrary{arrows.meta,calc}
\usepackage[font=small,labelfont=bf,labelsep=period]{caption}
\usepackage[unicode,pdfencoding=auto]{hyperref}
\definecolor{ink}{HTML}{173642}
\definecolor{sea}{HTML}{006C67}
\definecolor{rust}{HTML}{A34322}
\definecolor{muted}{HTML}{506875}
\definecolor{pale}{HTML}{E9F3F2}
\hypersetup{pdftitle={Five points and the parallel postulate: an algebraic proof of independence in Tarski geometry},pdfauthor={Mingli Yuan},colorlinks=true,linkcolor=sea,citecolor=sea,urlcolor=sea}
\setlist{itemsep=3pt,topsep=5pt,parsep=1pt}
\newtheoremstyle{result}{8pt}{8pt}{\itshape}{}{\color{ink}\bfseries}{.}{.45em}{}
\theoremstyle{result}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{prop}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{cor}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{example}[theorem]{Example}

\numberwithin{equation}{section}
\newcommand{\RR}{\mathbb R}
\newcommand{\ZZ}{\mathbb Z}

\newcommand{\norm}[1]{\lVert#1\rVert}

\newcommand{\doi}[1]{\href{https://doi.org/#1}{doi:\,#1}}
\newcommand{\front}[1]{\thispagestyle{plain}
\noindent{\small\sffamily\color{sea}Foundations of geometry\hfill 13 December 2026}\par
\vspace{7pt}\hrule height .5pt\vspace{17pt}
\noindent{\LARGE\bfseries\color{ink}\linespread{1.10}\selectfont #1\par}
\vspace{10pt}\noindent{\large\href{https://orcid.org/0000-0002-6202-5671}{Mingli Yuan}}\par\vspace{15pt}}
\newenvironment{summary}{\begingroup\small\noindent\textbf{Abstract.}\enspace}{\par\endgroup}
\newcommand{\keywords}[1]{\par\smallskip\noindent{\small\textit{Keywords.} #1}\par}

\newcommand{\bb}[2]{\langle #1,#2\rangle_k}

\newcommand{\proj}{\operatorname{pr}}
\newcommand{\detp}[2]{\det(#1,#2)}
\newcommand{\bet}[3]{\mathsf B(#1,#2,#3)}

\newcommand{\ax}[1]{\textup{(A#1)}}
\newcommand{\D}{D_k}
\newcommand{\M}{M_k}
\newcommand{\lift}[1]{\widehat{#1}}

\begin{document}
\front{Five points and the parallel postulate\\[5pt]
{\large\normalfont\itshape An algebraic proof of independence in Tarski geometry}}
\begin{summary}
Mark the centre and the four corners of a square. In two models of
neutral plane geometry all atomic betweenness and segment-congruence
statements on these five points have the same truth values. Yet the
two further points required by Tarski's Euclidean axiom exist in
only one of the two models. We use this configuration to give a
self-contained proof of independence, including full set continuity.
A normalized null lift supplies a single formula for segment
construction and the five-segment axiom in both models. For squares
of half-side $a$ in the disc $k\|p\|^2<1$, the required extension
exists exactly when $10ka^2<1$. The square comes from an integral
orbit. A determinant bound shows that no noncollinear subset of
this orbit permits unrestricted segment construction. Over ordered
fields the same calculation separates the square roots needed for segment construction
from the completeness needed for continuity.
\end{summary}

\section{A question about five points}

Consider a square with opposite corners $x,v$ and remaining corners
$y,z$. Its centre $u$ belongs to both diagonals. Extend the two sides
from $x$ beyond $y$ and $z$. Can one join a point of one extension
to a point of the other by a segment through $v$?

In the Euclidean plane, doubling each side from $x$ works. In a
sufficiently tight open disc, both extensions end too soon. The
difficulty in using this observation is that ordinary lengths on a
bounded disc also prevent us from copying arbitrary segments along
rays. A model of neutral geometry must still allow all such copies.

Write $[p,q]$ for a closed segment and $\bet p q r$ for $q\in[p,r]$.
The precise axiom we test is Tarski's Euclidean axiom
\begin{equation*}\tag{A10}\label{eq:euclid}
\begin{gathered}
 \bet x u v\ \land\ \bet y u z\ \land\ x\ne u\\
 \Longrightarrow\ \exists b,c\quad
 \bet x y b\ \land\ \bet x z c\ \land\ \bet b v c .
\end{gathered}
\end{equation*}
All five input points are universally quantified. This formulation
lets us avoid any conversion between versions of the parallel
postulate.

\begin{theorem}[Independence with a common five-point diagram]\label{thm:main}
There are two real planes satisfying \ax{1}--\ax{9} and \ax{11}
as specified below. One satisfies \eqref{eq:euclid} and the other
refutes it. Their induced structures on the marked points
\begin{equation}\label{eq:points}
 x=(-a,-a),\quad y=(a,-a),\quad z=(-a,a),\quad
 u=(0,0),\quad v=(a,a),\qquad a=2/3,
\end{equation}
are identical in the language of equality, betweenness and
segment congruence. These points witness the failure in the second
plane.
\end{theorem}

\paragraph{Background and scope.}
The independence theorem is classical. We follow the axiom tradition
of Schwabh\"auser, Szmielew and Tarski \cite{sst,tg}. Makarios
\cite{makarios} formalized a Klein model in Isabelle, developing
projective geometry. Harrison \cite{harrison} uses a direct algebraic
congruence test on the ball and transports configurations by isometries.
Sutton \cite{sutton} treats a parameterized family of planes in Lean
for Hilbert's axioms and Playfair's postulate. Beeson, Boutry and
Narboux \cite{bbn} give a proof-theoretic approach to the first-order
problem. Our argument arose from a question about
Metamath's formulation \cite{mm} and an arithmetic model of a
four-regular tree \cite{cayley}.

Our proof uses the familiar flat and Klein models. Our construction gives one extension calculation even at parameter
zero, and compares exactly what the same five points determine
in both models. The calculation works directly with the two
primitive relations. No metric triangle inequality, classification
of isometries or theory of parallel lines is required.

\section{The axiom list and the models}\label{sec:axioms}

We write $pq\equiv rs$ for segment congruence. Variables range over
points unless otherwise specified. Universal quantifiers are implicit
on free variables. Betweenness includes the endpoints. We use the
following list, with \eqref{eq:euclid} kept separate.

\begin{description}[leftmargin=3.6em,style=multiline,labelwidth=2.9em,font=\normalfont\bfseries]
\item[A1] $pq\equiv qp$.
\item[A2] If $pq\equiv rs$ and $pq\equiv tu$, then $rs\equiv tu$.
\item[A3] If $pq\equiv rr$, then $p=q$.
\item[A4] Given $p,q,b,c$ there exists $z$ with
$\bet p q z$ and $qz\equiv bc$.
\item[A5] Suppose $p\ne q$, $\bet p q z$ and $\bet {p'}{q'}{z'}$.
If
\[
 pq\equiv p'q',\quad qz\equiv q'z',\quad
 pf\equiv p'f',\quad qf\equiv q'f',
\]
then $zf\equiv z'f'$.
\item[A6] $\bet p q p$ implies $p=q$.
\item[A7] $\bet x u z$ and $\bet y v z$ imply that some $w$
satisfies $\bet u w y$ and $\bet v w x$.
\item[A8] There exist three noncollinear points. Three points are
collinear when one lies between the other two in some order.
\item[A9] If $p\ne q$, any three points $f$ satisfying $fp\equiv fq$
are collinear.
\item[A11] For all subsets $S,T$ of the plane, if some $a$ satisfies
$\bet a x y$ for every $x\in S,y\in T$, then some $b$ satisfies
$\bet x b y$ for every such pair.
\end{description}

We take full set quantification in \ax{11}. It implies every instance
obtained by restricting to definable sets, including the usual
first-order continuity scheme. A claim about the converse would
require distinguishing the two logics.

\subsection{A congruence test with no radicals}
For a real parameter $k\ge0$ define
\[
 f_p=1-k\norm{p}^2,\qquad
 \D=\{p\in\RR^2:f_p>0\}.
\]
Segments are the ordinary affine segments of this convex domain.
With $\detp pq=p_1q_2-p_2q_1$, set
\begin{equation}\label{eq:rational}
 \M(p,q)=\frac{\norm{p-q}^2-k\detp pq^2}{f_pf_q},
 \qquad pq\equiv bc\ \Longleftrightarrow\ \M(p,q)=\M(b,c).
\end{equation}
The notation $\detp pq^2$ denotes the square of the determinant.
At $k=0$ this is squared Euclidean distance. At $k=1$ it is
Harrison's congruence invariant on the open unit ball, since
\begin{equation}\label{eq:gram}
        1+k\M(p,q)=\frac{(1-kp\cdot q)^2}{f_pf_q}.
\end{equation}
The identity follows from
$\detp pq^2=\norm p^2\norm q^2-(p\cdot q)^2$.
The numerator of \eqref{eq:rational} is at least
$f_p\norm{p-q}^2$ because $\detp pq=\detp p{(q-p)}$.
This proves \ax{1}--\ax{3} by symmetry, transitivity of equality
and strict positivity off the diagonal.

\section{A common lift for the two geometries}\label{sec:lift}

The usual hyperboloid pairing tends to a constant in a flat limit.
Keeping one additional coordinate retains the information needed
to copy a segment. The construction is a choice of coordinates on
a light cone, related to the homogeneous models in \cite{lhr}.
We give the formulas to cover $k=0$ without dividing by $k$.

For triples $(u,X,n)$ with $X\in\RR^2$ define the symmetric form
\[
 \bb{(u,X,n)}{(v,Y,m)}
      =u m+v n+k n m-X\cdot Y .
\]
Write $H(u,X,n)=u+kn$, $\proj(u,X,n)=(H,X)$ and
$W=(-k,0,1)$, where the middle zero is a two-vector. Then
\begin{equation}\label{eq:kernel}
 \ker\proj=\RR W,\qquad
 \bb W{(u,X,n)}=u,\qquad \bb W W=-k .
\end{equation}

\begin{lemma}[Normalized lift]\label{lem:lift}
The unique null vector $P$ with first coordinate $1$, $H_P>0$
and $X_P/H_P=p$ is
\begin{equation}\label{eq:p}
  h_p=\sqrt{f_p},\qquad
  P=\lift p=\left(1,\frac p{h_p},
         \frac{\norm p^2}{h_p(1+h_p)}\right),\qquad H_P=\frac1{h_p}.
\end{equation}
These vectors represent the whole domain $\D$. Put
$d(p,q)=\bb{P}{Q}$, with upper-case letters denoting lifts.
Then
\begin{align}
  1+kd(p,q)&=H_PH_Q-kX_P\cdot X_Q,\label{eq:one}\\
  \M(p,q)&=d(p,q)(2+kd(p,q)).\label{eq:two}
\end{align}
In particular $d$ is nonnegative and gives exactly the same
congruence relation as $\M$.
\end{lemma}

\begin{proof}
For $P=(1,X,n)$ the null condition is $2n+kn^2=\norm X^2$.
It implies $H_P^2=1+k\norm X^2$. For positive $H_P$ this gives
$f_p=H_P^{-2}$, then $X=H_Pp$ and $n=\norm X^2/(1+H_P)$.
These steps reverse to give \eqref{eq:p}. Expanding gives
\eqref{eq:one}. For $k>0$ its right hand side is
$(1-kp\cdot q)/(h_ph_q)>0$ by Cauchy--Schwarz. Its square is
$1+k\M(p,q)\ge1$ by \eqref{eq:gram}, so $d\ge0$ and
\eqref{eq:two} follows. At $k=0$ the lift is
$(1,p,\norm p^2/2)$ and $d=\norm{p-q}^2/2$ directly.
Finally $s\mapsto s(2+ks)$ is strictly increasing for $s\ge0$.
\end{proof}

For $k=1$ the pair $\proj(P)$ is the familiar unit hyperboloid lift.
For $k=0$ the same projection forgets the last coordinate of a
paraboloid. Retaining that coordinate allows us to use bilinearity
also in the flat plane.

\section{The extension identity}\label{sec:ray}

Fix distinct $p,q$ and a prescribed value $s\ge0$. We seek $z$ on
the ray from $p$ through $q$, at or beyond $q$, such that $d(q,z)=s$.

\begin{theorem}[One formula for construction and comparison]\label{thm:ext}
With $r=d(p,q)>0$ define
\begin{equation}\label{eq:t}
 t=\sqrt{\frac{s(2+ks)}{r(2+kr)}},\qquad
 \beta=s+rt,\qquad \alpha=1+t+k\beta .
\end{equation}
There is a unique $z$ with $\bet p q z$ and $d(q,z)=s$.
Its lift and its comparison with every fourth point $f$ are
\begin{equation}\label{eq:ext}
 \boxed{\quad Z=\alpha Q-tP+\beta W,\qquad
     d(z,f)=\alpha d(q,f)-t d(p,f)+\beta .\quad}
\end{equation}
\end{theorem}

\begin{proof}
Form the vector on the right. Its first coordinate is
$\alpha-t-k\beta=1$. By \eqref{eq:kernel},
$\bb Q Z=-tr+\beta=s$. Direct expansion gives
\begin{align*}
 \bb Z Z
 &=2\beta(\alpha-t)-k\beta^2-2\alpha tr\\
 &=2\beta+k\beta^2-2(1+t+k\beta)tr\\
 &=s(2+ks)-r(2+kr)t^2=0 .
\end{align*}
It remains to check the sheet and the order. We have
$H_Z^2=1+k\norm{X_Z}^2$. If $H_Z<0$, Cauchy--Schwarz gives
\[
 H_Q H_Z-k X_Q\cdot X_Z
 \le -H_Q|H_Z|+k\norm{X_Q}\norm{X_Z}<0 .
\]
The left side is $1+ks$ by the algebraic identity
\eqref{eq:one} for vectors with first coordinate one. Thus $H_Z>0$
and Lemma~\ref{lem:lift} gives $z\in\D$.
Projecting along $W$ yields the explicit convex combination
\begin{equation}\label{eq:convex}
 q=\frac{H_Z}{H_Z+tH_P}z+\frac{tH_P}{H_Z+tH_P}p .
\end{equation}
This includes $s=t=0$, when $z=q$.

Conversely write $q=(1-\lambda)p+\lambda z$ with $0<\lambda\le1$,
using $p\ne q$. Then
$\proj Z=\alpha\proj Q-t\proj P$ for
$\alpha=H_Z/(\lambda H_Q)$ and
$t=(1-\lambda)H_Z/(\lambda H_P)\ge0$.
By \eqref{eq:kernel}, $Z=\alpha Q-tP+\beta W$ for some $\beta$.
The first coordinate forces $\alpha=1+t+k\beta$ and pairing with
$Q$ forces $\beta=s+rt$. Nullity now gives \eqref{eq:t} with the
nonnegative root. Pairing with $F$ proves the comparison formula.
\end{proof}

\begin{cor}\label{cor:45}
Each $\D$ satisfies segment construction \ax{4} and the
five-segment axiom \ax{5}.
\end{cor}
\begin{proof}
Take $s=d(b,c)$ in the theorem for \ax{4}. If $p=q$, use any
auxiliary point distinct from $q$ as the starting point. The required
$\bet q q z$ always holds. For \ax{5} the four input congruences
identify $r,s,d(p,f),d(q,f)$ in the two configurations.
The comparison formula therefore gives the same output. Distinctness
of $p',q'$ follows from $r>0$.
\end{proof}

There is a useful three-coordinate version for $k=1$. Put
$R=1+r$, $S=1+s$. Then
\begin{equation}\label{eq:three}
 t^2=\frac{S^2-1}{R^2-1},\qquad
 \proj Z=(S+Rt)\proj Q-t\proj P .
\end{equation}
For $k=0$, \eqref{eq:ext} gives $z=q+t(q-p)$ with $t=\sqrt{s/r}$.
The term $\beta W$ in the common lift accounts for the constant
term in the comparison formula in both cases.

\section{Order, dimension and continuity}\label{sec:order}

\paragraph{Betweenness.}
A degenerate segment is a singleton, proving \ax{6}. For inner
Pasch \ax{7} put
\[
 u=(1-\lambda)x+\lambda z,\qquad
 v=(1-\mu)y+\mu z,\qquad \lambda,\mu\in[0,1].
\]
If $D=\lambda+\mu-\lambda\mu>0$, then
\[
 w=\frac{\mu u+\lambda(1-\mu)y}{D}
   =\frac{\lambda v+\mu(1-\lambda)x}{D}
\]
belongs to both required segments. If $D=0$, then $\lambda=\mu=0$
and $w=x$ works. Convexity keeps the witness inside $\D$.

\paragraph{Dimension.}
A small coordinate triangle gives \ax{8}. For \ax{9}, writing
$P=(1,X_P,n_P)$ and similarly for $Q,F$, we have
\[
   d(f,p)=d(f,q)
   \quad\Longleftrightarrow\quad
      f\cdot(X_P-X_Q)=n_P-n_Q .
\]
Indeed subtraction gives this identity after division by $H_F>0$.
The map $p\mapsto X_P$ is injective since $H_P$ is the positive
square root of $1+k\norm{X_P}^2$. Thus for distinct $p,q$ the equation
defines an affine line. Three of its points can be ordered along it.

\begin{lemma}[Continuity on a convex domain]\label{lem:continuity}
Every nonempty convex subset of a real affine space, with ordinary
closed segments, satisfies \ax{11}.
\end{lemma}
\begin{proof}
If either set is empty, any point works. If $S\subseteq\{a\}$,
use $a$. Otherwise choose $x_0\in S$ distinct from $a$. Every
$y\in T$ lies on the ray from $a$ through $x_0$, at or beyond
$x_0$. Fixing one such $y$ shows that every $x\in S$ is on this
ray as well. In the affine coordinate with $a=0$ and $x_0=1$,
every member of $T$ is an upper bound of $S$. The supremum of $S$
is between each $x$ and each $y$. Since it lies in any one such
segment, it belongs to the domain, even when the domain is open.
\end{proof}

\section{The extension that distinguishes the models}\label{sec:five}

In the flat plane let $u=(1-\lambda)x+\lambda v=(1-\mu)y+\mu z$
as in the premise of \eqref{eq:euclid}. Then $\lambda>0$ and
\[
 b=x+\frac{y-x}{\lambda},\qquad c=x+\frac{z-x}{\lambda}
\]
are admissible. Indeed $y\in[x,b]$, $z\in[x,c]$, and
$v=(1-\mu)b+\mu c$. This includes collinear and coincident inputs
whenever the premise holds.

\begin{prop}[Sharp square threshold]\label{prop:threshold}
Let $a>0$, $2ka^2<1$, and take the points in \eqref{eq:points}
with this half-side $a$. The conclusion of \eqref{eq:euclid} for
these points holds in $\D$ exactly when $10ka^2<1$.
\end{prop}
\begin{proof}
The two candidate endpoints have the form $b=(s,-a)$ and
$c=(-a,t)$ with $s,t\ge a$. The linear functional
$\ell(p)=p_1+p_2$ takes the value $2a$ at $v$. If $v\in[b,c]$,
then $\max(s-a,t-a)\ge2a$. Thus one of $s,t$ is at least $3a$,
forcing $k(9a^2+a^2)<1$. Conversely $s=t=3a$ gives admissible
points when this inequality holds, and $v$ is their midpoint.
\end{proof}

\begin{figure}[tb]
\centering
\begin{tikzpicture}[line cap=round,line join=round, dot/.style={circle,inner sep=1.75pt,draw=white,line width=.4pt,fill=ink}, lab/.style={font=\small}]
\begin{scope}[x=1.23cm,y=1.23cm]
\draw[muted] (-1,3)--(-1,-1)--(3,-1);
\draw[ink,thick] (-1,-1)--(1,1);
\draw[sea,thick] (-1,1)--(1,-1);
\draw[rust,very thick] (-1,3)--(3,-1);
\node[dot,label={[lab]below left:$x$}] at (-1,-1){};
\node[dot,fill=sea,label={[lab]left:$z$}] at (-1,1){};
\node[dot,fill=sea,label={[lab]below:$y$}] at (1,-1){};
\node[dot,label={[lab]left:$u$}] at (0,0){};
\node[dot,fill=rust,label={[lab]above right:$v$}] at (1,1){};
\node[dot,fill=rust,label={[lab]left:$c$}] at (-1,3){};
\node[dot,fill=rust,label={[lab]right:$b$}] at (3,-1){};
\node[lab,text=rust] at (1.65,2.55) {$v=(b+c)/2$};
\node[lab] at (1,-1.96) {Euclidean plane, $k=0$};
\end{scope}
\begin{scope}[shift={(8.35cm,1.23cm)},x=1.03cm,y=1.03cm]
\begin{scope}
\clip (0,0) circle[radius=3];
\fill[pale] (-4,5)--(5,-4)--(-4,-4)--cycle;
\draw[sea,densely dashed] (-4,5)--(5,-4);
\end{scope}
\draw[muted] (0,0) circle[radius=3];
\draw[muted] (-2,2)--(-2,-2)--(2,-2);
\draw[rust,very thick] (-2,2)--(-2,{sqrt(5)}) (2,-2)--({sqrt(5)},-2);
\draw[rust,fill=white] (-2,{sqrt(5)}) circle[radius=1.6pt] ({sqrt(5)},-2) circle[radius=1.6pt];
\draw[ink,thick] (-2,-2)--(2,2);
\draw[sea,thick] (-2,2)--(2,-2);
\node[dot,label={[lab]below left=3pt:$x$}] at (-2,-2){};
\node[dot,fill=sea] at (-2,2){};
\node[lab] at (-2.56,2.07) {$z$};
\node[dot,fill=sea,label={[lab]below right=4pt:$y$}] at (2,-2){};
\node[dot,label={[lab]left:$u$}] at (0,0){};
\node[dot,fill=rust,label={[lab]above right:$v$}] at (2,2){};
\node[lab,text=sea] at (.36,2.12) {$\ell=1/3$};
\draw[sea,thin] (.15,1.9)--(-.36,1.36);
\node[lab] at (0,-3.53) {Klein disc, $k=1$};
\end{scope}
\end{tikzpicture}
\caption{The same five points at two parameters. In the flat plane
$b,c$ can be chosen as shown. In the unit disc every candidate segment
lies in the shaded half-plane $\ell<1/3$, whereas $\ell(v)=4/3$.
The open circles indicate excluded boundary points.}
\label{fig:five}
\end{figure}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Take $k=0$ and $k=1$. Sections~\ref{sec:axioms}--\ref{sec:order}
give all common axioms. At $a=2/3$ the four corners have squared
norm $8/9$, so both models contain all five points. The diagonals
meet at $u\ne x$ and Proposition~\ref{prop:threshold} gives failure
at $k=1$. The preceding flat construction proves the other direction.

The equality and betweenness tables agree by definition. For
congruence, the four corners have common $H=(1-2ka^2)^{-1/2}$ and
common last coordinate $n=2a^2H^2/(1+H)$. The three nonzero
$d$-values, in order from centre to corner, along a side and along a
diagonal, are
\[
            n,\qquad 2a^2H^2,\qquad 4a^2H^2 .
\]
For two corners the last two values follow from
$d(p,q)=\norm{X_P-X_Q}^2/2$ at equal $n$.
They are strictly ordered for both parameters. Thus precisely the
same pairs of segments are congruent. This proves the induced
structure assertion, including all repeated arguments.
\end{proof}

It follows by soundness that neither \eqref{eq:euclid} nor its
negation follows from the remaining axioms. The same two structures
give the result for the first-order continuity scheme. More locally,
the existential conclusion of \eqref{eq:euclid} on its premise cannot
be replaced, uniformly in these models, by a quantifier-free formula
in the five inputs using just the two relations and equality.
For fixed $a=2/3$ the change occurs at $k=9/40$, as long as the
points stay in the domain. This is the threshold for the chosen
tuple. The universal axiom already fails for every real $k>0$,
by choosing $a=2/(3\sqrt{k})$.

\subsection{Why these particular five points?}\label{sec:origin}
The scale $2/3$ is forced by a choice of integral orbit. Put
\[
 \varepsilon=(-1+i)/\sqrt2,\qquad J\tau=-1/\tau,\qquad
 U\tau=-1/(\tau+\sqrt2),\qquad w(\tau)=\frac{\tau-\varepsilon}{\tau-\bar\varepsilon}.
\]
Since $w(U\tau)=-iw(\tau)$ and $w(J\varepsilon)=(1-i)/2$, projection by
$p=2w/(1+|w|^2)$ sends $\varepsilon$ and $U^jJ\varepsilon$, $0\le j<4$,
to the centre and four corners of \eqref{eq:points}.

Their vectors $\proj P$ are $O=(1,0,0)$ and $(3,\pm2,\pm2)$.
These are the first two integral levels of the upper unit sheet.
Height $2$ would require $X_1^2+X_2^2=3$ in integers.
The companion paper \cite{cayley} recovers these coordinates from
readings of the scalar $-\operatorname{Re}\tau/\operatorname{Im}\tau$.

Every vertex of that Cayley tree yields such a counterexample.
Indeed a Lorentz transformation preserving the upper sheet preserves
the pairing. It also preserves betweenness in Klein coordinates.
A point of a segment is represented by a linear combination of
the endpoint vectors with nonnegative coefficients of positive sum.
After a linear transformation, dividing by the new positive time
coordinate gives another convex combination. The inverse works as
well. Applying a word in $U,J$ thus transports the entire obstruction,
including the nonexistence of the two witnesses.

\section{Why the integral points cannot suffice}\label{sec:integral}

The disc supplies the witnesses for \ax{4}. How much of it can we
discard? At $k=1$ write $P$ for the three-vector $\proj\lift p$
and $[P,Q]_L=H_PH_Q-X_P\cdot X_Q$. Thus $[P,Q]_L=1+d(p,q)$.
Let $\Lambda$ consist of the integral vectors on the upper unit
sheet. We identify them with their Klein projections. In these
coordinates the four cyclic readings of \cite{cayley} are
\[
 (a_0,a_1,a_2,a_3)
  =(H-X_1+X_2,\ H-X_1-X_2,\ H+X_1-X_2,\ H+X_1+X_2).
\]
The first three recover $(H,X_1,X_2)$ as
$\tfrac12(a_0+a_2,a_2-a_1,a_0-a_1)$. Thus we can compute all
pairings from the readings, and \eqref{eq:three} propagates each
one by the same rule $a_j(Z)=(S+Rt)a_j(Q)-t a_j(P)$.

For example, take $p=y$, $q=u$ in \eqref{eq:points} and copy $xy$.
Then $R=3$, $S=9$ and $t=\sqrt{10}$, so the unique continuation
is $(9,-2\sqrt{10},2\sqrt{10})$. It leaves $\Lambda$. Could some
other choice of integral points work?

\begin{lemma}[An integral copy test]\label{lem:pell}
Let $P,Q\in\Lambda$ be distinct and put $R=[P,Q]_L$.
Let $g$ be the positive gcd of the three entries of $RQ-P$ and
$D=(R^2-1)/g^2$. For a target pairing $S\in\ZZ_{\ge1}$, the
continuation beyond $Q$ belongs to $\Lambda$ if and only if
\begin{equation}\label{eq:pell}
                  S^2-Dj^2=1\qquad\text{for some }j\in\ZZ .
\end{equation}
\end{lemma}
\begin{proof}
The vector $V=(RQ-P)/g$ is primitive and $[V,V]_L=-D$, so $D$ is a
positive integer. In fact it is nonsquare since $R^2-1$ lies strictly
between $(R-1)^2$ and $R^2$. By \eqref{eq:three} the copy is
$Z=SQ+gtV$. By B\'ezout's identity $gtV$ is integral exactly when
$gt$ is an integer. Now $(gt)^2=(S^2-1)/D$.
\end{proof}

\begin{theorem}[A finite bound on copies]\label{thm:discrete}
Choose $P_0,P_1,B\in\Lambda$ with noncollinear projections. Set
$R=[P_0,P_1]_L$ and continue in equal steps
$P_{n+2}=2R P_{n+1}-P_n$. Put $\Delta=|\det(P_0,P_1,B)|$.
Let $I$ be the set of indices $n\ge0$ for which $BP_n$ can be copied
from $P_1$ along the ray from $P_0$ through $P_1$ with an integral
endpoint. Then $|I|$ is at most the number of positive divisors of
$\Delta^2$.
Consequently no subset of $\Lambda$ with the inherited relations
satisfies both \ax{4} and \ax{8}.
\end{theorem}
\begin{proof}
The recursion is \eqref{eq:three} with $S=R$, $t=1$.
All its points are integral and all consecutive pairings equal $R$.
The determinant of $(P_n,P_{n+1},B)$ is constant and nonzero.
Write $S_n=[B,P_n]_L$ and $E_n=S_{n+1}-RS_n$.
The determinant of the Lorentz Gram matrix of this triple is
\begin{equation}\label{eq:det}
 \Delta^2=(R^2-1)(S_n^2-1)-E_n^2 ,
\end{equation}
since the matrix of the Lorentz form has determinant $1$.
For every successful copy, Lemma~\ref{lem:pell} implies that
$T_n=\sqrt{(R^2-1)(S_n^2-1)}$ is an integer, namely $gD|j|$.
Thus $(T_n-E_n)(T_n+E_n)=\Delta^2$ is a factorization into positive
integers. Its first factor determines the second, hence also $E_n$.
But $E_{n+1}-E_n=(R-1)(S_{n+1}+S_n)>0$ by the recursion.
This proves the bound. If a subset satisfied both axioms, \ax{8}
would supply the initial triple and \ax{4} would force the entire
sequence by uniqueness. It would then force a successful copy for
every $n$, a contradiction.
\end{proof}

\paragraph{Relation to integer distances.}
The finiteness of $I$ can also be deduced from Eppstein's
non-Euclidean Erd\H os--Anning theorem \cite[Theorem~8]{eppstein}.
To see the link, fix $D$ as in Lemma~\ref{lem:pell} for $P_0,P_1$.
The positive units $S+j\sqrt D$ of norm one with $S,j\in\ZZ$
form a cyclic group. There is a least unit $\epsilon>1$ since
$R+g\sqrt D$ is one candidate and bounded intervals above $1$ contain
only finitely many. Division by powers of $\epsilon$ proves the claim.
The hyperbolic length for pairing $S$ is
$\log(S+\sqrt{S^2-1})$. In units of $\log\epsilon$, the step length
and every successful $BP_n$ therefore have integral length. For
$n\in I$, the point $P_n$ is at integer distances from all three of
$P_0,P_1,B$ in this rescaled complete hyperbolic plane. Eppstein's
theorem applies to this noncollinear triple. Equation~\eqref{eq:det}
gives a direct arithmetic bound by assigning each successful index
a distinct divisor.

\section{Which square roots does the proof use?}\label{sec:fields}

The formula \eqref{eq:rational} defines a relation over any ordered
field $F$, without assuming a square root function. In this section
$\D\subset F^2$ and $k\in F_{\ge0}$. An ordered field is
\emph{Pythagorean} if every sum of two squares is a square, and
\emph{Euclidean} if every positive element is a square. These classes
also enter the coordinatization of Hilbert planes
\cite[\S\S16, 21, 43]{hartshorne}. We ask only what segment
construction requires for this fixed family of primitive relations.

\begin{theorem}[Field criterion for segment construction]\label{thm:field}
In $\D$ with the rational test \eqref{eq:rational}, \ax{4} holds
if and only if both of the following conditions hold.
\begin{enumerate}[label=\textup{(\roman*)}]
\item $F$ is Pythagorean.
\item For every $b\in F$ with $1-kb^2>0$, the element $1-kb^2$
is a square in $F$.
\end{enumerate}
Consequently \ax{4} requires exactly a Pythagorean field at $k=0$,
and exactly a Euclidean field at $k=1$.
\end{theorem}

\begin{proof}
Assume \ax{4}. Copy any segment from the origin along the positive
first axis, using a nonzero starting point on the negative axis and
the origin as middle point. If the endpoint is $(t,0)$, then
\[
          \M(0,(t,0))=\frac{t^2}{1-kt^2}.
\]
First copy the segment from $0$ to $\lambda(x,y)$ with $\lambda>0$
small enough to stay inside the domain. Equality and cancellation
give $t^2=\lambda^2(x^2+y^2)$, proving (i).
For (ii) put $h=1-kb^2>0$ and choose $e>0$ with $ke^2<h$.
Copy the segment between $(b,0)$ and $(b,e)$. Its value is
$e^2/(h-ke^2)$, so $ht^2=e^2$. In particular $h=(e/t)^2$.
All small choices use just field arithmetic. For $C\ge0,L>0$,
the choice $\lambda=L/(1+C+L)$ gives $C\lambda^2<L$.

Conversely (i) supplies $\norm p$ and (ii) supplies
$h_p=\sqrt{1-k\norm p^2}$. It remains to take the square root in
\eqref{eq:t}. By \eqref{eq:two} it is the square root of a ratio of
two $\M$-values. Both values are squares. Indeed for $p\ne0$
write $R=\norm p$, $q_\parallel=p\cdot q/R$ and
$q_\perp=\detp pq/R$. Then
\[
  \norm{p-q}^2-k\detp pq^2
    =(R-q_\parallel)^2+(1-kR^2)q_\perp^2
\]
is a square by (i) and (ii), as is $f_pf_q$. The case $p=0$ is
immediate. Theorem~\ref{thm:ext} now works over $F$, since the
remaining inequalities use only order and the two-dimensional
Cauchy--Schwarz inequality. This proves \ax{4}.

At $k=0$ condition (ii) is automatic. At $k=1$ apply it to
$b=(w-1)/(w+1)$ for any $w>0$. Then
$1-b^2=4w/(w+1)^2$, so $w$ is a square. The converse is immediate.
\end{proof}

\begin{example}[A nonsquare parameter]\label{ex:series}
Order $F=\RR((t))$ by the sign of the leading coefficient, with
$t$ positive infinitesimal. A positive series is a square precisely
when its least exponent is even. After removing that power and the
positive leading coefficient, one obtains the square root recursively
by matching coefficients of a series beginning with $1$. Sums of
two squares have even least exponent unless both terms vanish, so
$F$ is Pythagorean. For $k=t$ and nonzero $b$, positivity of
$1-tb^2$ forces $tb^2$ to have positive least exponent, since that
exponent is odd. Thus $1-tb^2$ is a square. The model satisfies
\ax{4} even though $t$ has no square root in $F$.
\end{example}

\begin{prop}[Other axioms over ordered fields]\label{prop:fields}
For the rational test over any ordered field, \ax{1}--\ax{3}
and \ax{5}--\ax{9} hold. Axiom \ax{10} holds exactly when $k=0$.
Full set continuity \ax{11} holds exactly when $F$ is Dedekind complete.
\end{prop}
\begin{proof}
For \ax{5} and \ax{9} one may pass to a real closure of $F$ and use
the calculations above. Congruence is determined by a rational identity
on points of $F^2$. Betweenness among such points is also unchanged,
since for distinct endpoints the affine parameter is recovered by
division in any coordinate where they differ. Equal endpoints are
immediate. Thus the universal assertions descend. The proofs of
\ax{1}--\ax{3}, \ax{6} and \ax{7} work directly, and a sufficiently
small triangle supplies \ax{8}.

The flat proof of \ax{10} also works over $F$. For $k>0$, a square
near the boundary need not be available in $F$. Instead set
$M=1+1/k$, $h=1/(2(1+k))$, $\delta=h^2/(2M)$, and take
\[
 x=(0,0),\ y=(h,\delta),\ z=(-h,\delta),\
 u=(0,\delta),\ v=(0,h).
\]
We have $kM^2>1$, $0<\delta<h$ and $2kh^2<1$, so all inputs
are admissible and the premise holds. Every possible $b,c$ on the
two required rays has first coordinate of absolute value less than
$M$ and thus second coordinate less than $M\delta/h=h/2$.
Their segment misses $v$.

Finally the supremum argument of Lemma~\ref{lem:continuity} applies
over any Dedekind complete field. For the converse, let $E\subset F$
be nonempty and bounded above. Choose $l\in E$ and an upper bound
$r>l$. Map $[l,r]$ by an increasing affine map onto a short segment of
the first axis inside $\D$. Use the images of $E\cap[l,r]$ and of all
its upper bounds in $[l,r]$ as $S,T$, with the image of $l$ as $a$.
The witness given by \ax{11} lies on that segment, and its inverse
image is $\sup E$.
\end{proof}

In Example~\ref{ex:series}, every admissible nonzero square of the
form \eqref{eq:points} has $ka^2$ infinitesimal. All these squares
pass the extension test, yet the thin configuration in the proof
fails it. This distinction separates a witness valid in the real
model from the universal statement over an arbitrary ordered field.

\clearpage
\section{The match with Metamath}

For the problem in \cite{mm}, take the following components of a
structure in \texttt{TarskiG} that lies outside \texttt{TarskiGE}.
\begin{center}
\begin{tabular}{@{}ll@{}}
\toprule
Component& Interpretation\\\midrule
\texttt{Base}&$D_1$\\
\texttt{Itv}$(p,q)$&$[p,q]$\\
\texttt{dist}$(p,q)$&$M_1(p,q)$\\
\texttt{LineG}$(p,q)$, $p\ne q$&
$\{f\in D_1:f\in[p,q]\ \lor\ p\in[f,q]\ \lor\ q\in[p,f]\}$\\
\bottomrule
\end{tabular}
\end{center}
The component \texttt{dist} is used for equality of values. The
definition \texttt{df-trkg} requires the displayed line component
in addition to \href{https://us.metamath.org/mpeuni/df-trkgc.html}{\texttt{df-trkgc}}, \texttt{df-trkgb} and
\texttt{df-trkgcb}. It leaves the dimension axioms separate.
Our five points refute \texttt{df-trkge} directly. The Euclidean
side is also represented in the library by \texttt{eengtrkg} and
\texttt{eengtrkge}. This is a mathematical specification for a
formalization. The proof here has not been checked in Metamath.

\paragraph{Provenance.}
Mingli Yuan proposed applying the Cayley model to this problem.
OpenAI Codex assisted with the five-point example, extension formula,
determinant bound, ordered field arguments, literature comparison,
figures and English drafting. The independence theorem and both
underlying models are classical.

\end{document}